\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{fancyvrb}
\usepackage{url}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\Cp}{\mathbb{C}_p}
\newcommand{\Qp}{\mathbb{Q}_p}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Qpbar}{\overline{\mathbb{Q}}_p}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\Ga}{\mathbb{G}_{\mathrm{a}}}
\newcommand{\Gm}{\mathbb{G}_{\mathrm{m}}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\logp}{\log_p}
\newcommand{\house}[1]{\overline{\lvert #1\rvert}}
\DeclareUrlCommand\lean{\urlstyle{tt}}
\newcommand{\leans}[1]{\texttt{\detokenize{#1}}}

\fvset{frame=single,fontsize=\footnotesize,xleftmargin=1em,framesep=2mm}
\DeclareUnicodeCharacter{2102}{\ensuremath{\mathbb{C}}}
\DeclareUnicodeCharacter{211A}{\ensuremath{\mathbb{Q}}}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{2124}{\ensuremath{\mathbb{Z}}}
\DeclareUnicodeCharacter{2113}{\ensuremath{\ell}}
\DeclareUnicodeCharacter{03B2}{\ensuremath{\beta}}
\DeclareUnicodeCharacter{03C3}{\ensuremath{\sigma}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2209}{\ensuremath{\notin}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2228}{\ensuremath{\vee}}
\DeclareUnicodeCharacter{2211}{\ensuremath{\sum}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\neq}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2293}{\ensuremath{\sqcap}}
\DeclareUnicodeCharacter{21A5}{\ensuremath{\uparrow}}
\DeclareUnicodeCharacter{22A4}{\ensuremath{\top}}
\DeclareUnicodeCharacter{2016}{\ensuremath{\|}}
\DeclareUnicodeCharacter{2097}{\ensuremath{{}_{\ell}}}
\DeclareUnicodeCharacter{207B}{\ensuremath{{}^{-}}}
\DeclareUnicodeCharacter{00B9}{\ensuremath{{}^{1}}}
\DeclareUnicodeCharacter{221A}{\ensuremath{\surd}}
\DeclareUnicodeCharacter{2223}{\ensuremath{\mid}}

\begin{document}

\title[$\log_p 2\cdot\log_p(3+\sqrt2)$ is not a $p$-adic linear form in logarithms]{$\log_p 2
\cdot \log_p(3+\sqrt2)$ is not a $p$-adic linear form in logarithms}

\author{Shawn Krisman}


\date{\today}

\begin{abstract}
Let $p$ be a prime, $\Cp$ the completion of an algebraic closure of $\Qp$, $\Qbar$ the algebraic
numbers in $\Cp$, $L$ the $\QQ$-vector space of $p$-adic logarithms of algebraic numbers, and
$\cL=\Qbar+\Qbar L$ the space of $p$-adic linear forms in logarithms of algebraic numbers with
algebraic coefficients. We prove, in Lean~4 with Mathlib and from the three standard axioms only,
that $\logp 2\cdot\logp(3+\sqrt2)\notin\cL$ for every prime $p\equiv\pm3\pmod 8$, together with a
family of similar statements for real quadratic fields, and the general principle behind them: if
$\sigma$ is a continuous automorphism of $\Cp$ fixing a nonzero $t\in L$ and moving $u\in L$ to a
conjugate $\sigma u\neq\pm u$ of finite orbit, then $tu\notin\cL$. This is G.~Diaz's use of complex
conjugation with an element of $\Gal(\Qpbar/\Qp)$ in its place; the complex analogue
$\log2\cdot\log(3+\sqrt2)\notin\cL$ is open. The deep input is Roy's form of Waldschmidt's
linear-subgroup theorem for $\Ga^{d_0}\times\Gm^{d_1}$ over $\Cp$, with a derivative subspace, which
we also prove in Lean, from Philippon's multiplicity estimate; the strong six exponentials theorem
and the inhomogeneous Baker--Brumer theorem in two logarithms over $\Cp$ follow. The $p$-adic
linear-subgroup theorem has been used since Laurent and Roy, but we were unable to locate a proof
written for $\Cp$ of the version with derivatives. The Lean development is the proof of record; the
paper explains the statements, the route, and how to check the certificate. The code is available
at \url{https://github.com/telaviv/p-adic-log-products}.
\end{abstract}

\maketitle

\section{Main theorems}\label{sec:main}

Fix a prime $p$. Let $\Cp$ be the completion of an algebraic closure of $\Qp$, with the absolute
value $|\cdot|$ normalized by $|p|=p^{-1}$; it is complete and algebraically closed
\cite[Ch.~3]{Robert2000}. Let $\Qbar\subset\Cp$ be the set of elements algebraic over $\QQ$; it
is an algebraic closure of $\QQ$. Let
\[
  \cU=\{x\in\Cp : |x-1|<1\},\qquad
  \log x=\sum_{n\ge1}\frac{(-1)^{n+1}}{n}(x-1)^n\quad(x\in\cU),
\]
and, following Roy \cite[p.~24]{Roy1992},
\[
  L=\text{the $\QQ$-span of }\log(\Qbar\cap\cU),\qquad
  \cL=\Qbar+\Qbar\cdot L\subset\Cp .
\]
Every $\alpha\in\Qbar^\times$ has a power $\alpha^N$ with $\alpha^Np^{-m}\in\cU$ for some
$m\in\ZZ$, and $\logp\alpha:=N^{-1}\log(\alpha^Np^{-m})$ is the Iwasawa logarithm
($\logp p=0$); so $L=\logp(\Qbar^\times)$, and $\cL$ is the set of numbers
$\beta_0+\sum_i\beta_i\logp\alpha_i$ with $\beta_i\in\Qbar$ and $\alpha_i\in\Qbar^\times$:
the $p$-adic linear forms in logarithms of algebraic numbers with algebraic coefficients, with a
constant term.

The formalization is public at
\begin{center}
\url{https://github.com/telaviv/p-adic-log-products},
\end{center}
at the revision pinned in Section~\ref{sec:verify}. Its endpoints are the following five statements.
For each we give the name of the Lean declaration; Section~\ref{sec:defs} reproduces the Lean
definitions of $\cU$, $\log$, $\Qbar$, $L$, $\cL$ and of the numbers involved, which is what a reader
has to check to trust the certificate.

\begin{theorem}[\lean{LogIrr.e2_unconditional}, \lean{LogIrr.e2'_unconditional}]\label{thm:e2}
Let $p$ be a prime with $p\equiv3$ or $5\pmod 8$, and let $\sqrt2$ be either square root of $2$
in $\Cp$ (it lies in $\Qpbar\setminus\Qp$). Then
\[
  \logp2\cdot\logp(3+\sqrt2)\notin\cL
  \qquad\text{and}\qquad
  \logp2\cdot\logp(3-\sqrt2)\notin\cL .
\]
\end{theorem}

Theorem~\ref{thm:e2} is an instance of a uniform statement for real quadratic fields. For an
integer $d$ write $x=a'+b'\sqrt d$ for elements of $\ZZ[\sqrt d]$, $\bar x=a'-b'\sqrt d$ and
$N(x)=x\bar x$.

\begin{theorem}[\lean{LogIrr.Quad.main_unconditional}]
\label{thm:quad}
Let $d>0$ be an integer that is not a square modulo $p$, let $a\in\ZZ$ with $p\nmid a$ and
$|a|\ge2$, and let $x=a'+b'\sqrt d\in\ZZ[\sqrt d]$ with $a',b'>0$, $p\nmid N(x)$ and $|N(x)|\ge2$.
Then $\logp a\cdot\logp x\notin\cL$, and likewise $\logp a\cdot\logp\bar x\notin\cL$
(\lean{Quad.main'_unconditional}).
\end{theorem}

The instances in the repository (\lean{LogIrr/Inst/}) are: $d=2$, $x=3+\sqrt2$, $p\equiv\pm3\pmod8$,
any such $a$ (\lean{e2a_unconditional}; with $a=2$ this is Theorem~\ref{thm:e2}); $d=3$, $x=4+\sqrt3$,
$p\equiv\pm5\pmod{12}$, $p\neq13$ (\lean{e4_unconditional}); $d=5$, $x=4+\sqrt5$,
$p\equiv\pm2\pmod5$, $p\neq2,11$ (\lean{e5_unconditional}). The congruence conditions say that $d$
is a quadratic non-residue modulo $p$, and the excluded primes divide $N(x)$.

Both theorems come from one principle. Call $\sigma$ a \emph{continuous automorphism} of $\Cp$ if
it is an isometric ring automorphism (every element of $\Gal(\Qpbar/\Qp)$ extends uniquely to one,
Section~\ref{sec:galois}).

\begin{theorem}[\lean{LogIrr.thm51_pm_unconditional}, \lean{thm51_unconditional}]\label{thm:general}
Let $\sigma$ be a continuous automorphism of $\Cp$, let $t\in L$ be nonzero with $\sigma t=t$, and
let $u\in L$ be nonzero with $\sigma^n u=u$ for some $n\ge1$ and $\sigma u\neq\pm u$. Then
$tu\notin\cL$. More generally the conclusion holds if $\sigma t\in\Qbar+\Qbar t$, $t\neq0$, and
$u,\sigma u$ are linearly independent over $\QQ$.
\end{theorem}

This is \cite[Cor.~2(2)]{Diaz2007} with $\sigma$ in place of complex conjugation. Over $\CC$ the
only continuous automorphisms are the identity and conjugation, both of which fix $\log2$ and
$\log(3+\sqrt2)$, and $\log2\cdot\log(3+\sqrt2)\notin\cL$ is open
\cite{Diaz2007,Waldschmidt2005b,Waldschmidt2023}. Over $\Cp$ the group $\Gal(\Qpbar/\Qp)$ acts
continuously, which is the whole point.

The input to Theorem~\ref{thm:general} is Roy's form of Waldschmidt's linear-subgroup theorem for
$\Ga^{d_0}\times\Gm^{d_1}$ \cite[Theorem~1]{Roy1992}, \cite[Theorem~4.1]{Waldschmidt1988}, over
$\Cp$. For $d_0,d_1\ge0$ put $E=\Cp^{d_0}\times\Cp^{d_1}$. A $\Cp$-subspace of $E$ is
\emph{rational over $\Qbar$} if it is spanned by vectors with coordinates in $\Qbar$.

\begin{theorem}[\lean{LogIrr.Padic.waldschmidtTheorem1_p}]\label{thm:waldschmidt}
Let $Y\subset\Qbar^{d_0}\times L^{d_1}$ be a finite-dimensional $\QQ$-subspace of $E$, let
$W\subset E$ be a $\Cp$-subspace rational over $\Qbar$, and let $V\subset E$ be a $\Cp$-subspace
containing $Y$ and $W$. If $V\neq E$, there are $d_0',d_1'\ge0$ and a surjective $\Cp$-linear map
$s\colon E\to E'=\Cp^{d_0'}\times\Cp^{d_1'}$ with $s(\Qbar^{d_0}\times0)\subset\Qbar^{d_0'}\times0$
and $s(0\times\QQ^{d_1})\subset0\times\QQ^{d_1'}$, such that $W'=s(W)\neq E'$ and, with $Y'=s(Y)$,
\[
  \frac{d_1'+\dim_{\QQ}Y'}{d_0'+d_1'-\dim_{\Cp}W'}
  \;\le\;
  \frac{d_1}{d_0+d_1-\dim_{\Cp}V}.
\]
\end{theorem}

This is Roy's Theorem~1 verbatim for $K=\Cp$. Roy states it for $K=\CC$ and $K=\Cp$ at once, with a
period lattice $\Omega=0\times\omega\QQ^{d_1}$ where $\omega=2\pi i$ over $\CC$ and $\omega=0$ over
$\Cp$ \cite[p.~24]{Roy1992}; the terms $\dim_{\QQ}(Y\cap\Omega)$ of his inequality vanish
$p$-adically, and the Lean statement keeps them literally with $\Omega=0$
(Section~\ref{sec:defs}). Roy's reduction from Theorem~\ref{thm:waldschmidt} to his Corollary~2
is field-independent and is also formalized, so we get the two consequences that
Theorem~\ref{thm:general} actually uses.

\begin{corollary}[strong six exponentials over $\Cp$; \lean{LogIrr.royCor2}]\label{cor:six}
If $x_1,x_2\in\Cp$ are linearly independent over $\Qbar$ and $y_1,y_2,y_3\in\Cp$ are linearly
independent over $\Qbar$, then $x_iy_j\notin\cL$ for some $i,j$. Equivalently
\cite[Cor.~2]{Roy1992}: a $2\times3$ matrix with entries in $\cL$ whose rows and whose columns
are $\Qbar$-linearly independent has rank $2$.
\end{corollary}

\begin{corollary}[Baker--Brumer over $\Cp$, $n\le2$; \lean{LogIrr.bakerBrumer}]
\label{cor:baker}
A nonzero element of $L$ is transcendental. If $\ell_1,\ell_2\in L$ are linearly independent over
$\QQ$, then $1,\ell_1,\ell_2$ are linearly independent over $\Qbar$.
\end{corollary}

\subsection*{What is new}

The mathematics of Theorems~\ref{thm:e2}--\ref{thm:general} is a transposition of Diaz's
complex-conjugation argument \cite{Diaz2004,Diaz2007}, and Theorem~\ref{thm:waldschmidt} is a
statement Roy made in 1992 and attributed to Waldschmidt. The claims of novelty are therefore
modest and all of the form ``we could not find this in print'' (the search is recorded in
Section~\ref{sec:related}):
\begin{enumerate}
\item no statement of the form ``a product of two $p$-adic logarithms of algebraic numbers lies
  outside $\cL$'' was found in the literature; Momot \cite[\S1.3]{Momot2010} explicitly leaves the
  ultrametric analogue of Diaz's results to a further paper;
\item no proof written for $\Cp$ of the \emph{mixed} linear-subgroup theorem (a $\Ga$ factor,
  derivatives along a subspace $W\neq0$, a general $V$) was found; the published $p$-adic results
  are the Schneider case without derivatives \cite{Waldschmidt1981,Dasgupta2023} and the analytic
  subgroup theorem \cite{Matev2010,FuchsPham2015a,FuchsPham2015b};
\item we are not aware of an earlier machine-checked proof of any six-exponentials-type theorem,
  of a linear-subgroup theorem with derivatives, or of any $p$-adic transcendence theorem.
\end{enumerate}
The proof of record for everything in this paper is the Lean library \lean{LogIrr}
\cite{PadicLogProducts}, which depends only on Lean's three standard axioms and contains no
\lean{sorry}. The prose proofs were written first and the Lean files follow them; where they
differ, the Lean files are authoritative.

\section{The statements in Lean}\label{sec:defs}

Mathlib provides $\Cp$ as \leans{PadicComplex p}, written $\CC$\texttt{\_[p]}, with its norm, completeness
and algebraic closedness, and the generic exponential \lean{NormedSpace.exp}; it has no $p$-adic
logarithm, which the library defines. We reproduce the definitions on which the meaning of the
theorems depends (\lean{LogIrr/LogDisc.lean}, \lean{Lp.lean}, \lean{Arith.lean}). Throughout, \lean{p}
is a natural number with a \leans{Fact p.Prime} instance.

\begin{Verbatim}
def U : Set ℂ_[p] := {x | ‖x - 1‖ < 1}

noncomputable def logTerm (x : ℂ_[p]) (n : ℕ) : ℂ_[p] :=
  ((-1 : ℂ_[p]) ^ n / ((n : ℂ_[p]) + 1)) * (x - 1) ^ (n + 1)

noncomputable def logU (x : ℂ_[p]) : ℂ_[p] := ∑' n, logTerm p x n

abbrev Qb : IntermediateField ℚ ℂ_[p] := algebraicClosure ℚ ℂ_[p]

noncomputable def L : Submodule ℚ ℂ_[p] :=
  Submodule.span ℚ (logU p '' {x | x ∈ Qb p ∧ x ∈ U p})

noncomputable def Lt : Submodule (Qb p) ℂ_[p] :=
  Submodule.span (Qb p) (insert (1 : ℂ_[p]) (L p : Set ℂ_[p]))
\end{Verbatim}

So \leans{U p} is $\cU$, \leans{logU p} is the series $\log$ (with the junk value of a
non-convergent \lean{tsum} off the disc, never used), \leans{Qb p} is $\Qbar$, \leans{L p} is Roy's $L$
and \leans{Lt p} is $\cL$. The numbers of Theorem~\ref{thm:e2} are defined with $N=p^2-1$ and a
chosen square root \leans{s2 p} of $2$ in $\Qpbar\subset\Cp$:
\begin{Verbatim}
def N : ℕ := (p + 1) * (p - 1)
def tE  : ℂ_[p] := ((N p : ℂ_[p]))⁻¹ * logU p ((2 : ℂ_[p]) ^ N p)
def uE  : ℂ_[p] := ((N p : ℂ_[p]))⁻¹ * logU p ((3 + s2 p) ^ N p)
def uE' : ℂ_[p] := ((N p : ℂ_[p]))⁻¹ * logU p ((3 - s2 p) ^ N p)

theorem e2_unconditional (h8 : p % 8 = 3 ∨ p % 8 = 5) :
    tE p * uE p ∉ Lt p
\end{Verbatim}
(The actual definitions apply a ring homomorphism $\ZZ[\sqrt2]\to\Cp$ to $2$ and $3\pm\sqrt2$; the
display is the unfolded form.) Since $2^N,(3\pm\sqrt2)^N\equiv1\pmod p$ for $p\equiv\pm3\pmod8$,
these are $\logp2$, $\logp(3+\sqrt2)$, $\logp(3-\sqrt2)$ in the sense of Section~\ref{sec:main};
the identification with the Iwasawa logarithm is not needed inside the development, which works
with Roy's $L$ directly. Theorem~\ref{thm:quad} is stated for \leans{Quad.tInt p R a}, which is
$N^{-1}\log(a^N)$, and \leans{Quad.logN p R x}, which is $N^{-1}\log(x^N)$ with $x\in\ZZ[\sqrt d]$
mapped into $\Cp$ along a chosen root \lean{R} of $d$.

Theorem~\ref{thm:waldschmidt} is stated for an arbitrary field $K$ of characteristic $0$ and an
arbitrary $\QQ$-subspace \lean{LK} playing the role of $L$ (\lean{LogIrr/Roy/Theorem1.lean}); with
\leans{E K d0 d1} the product $(\mathrm{Fin}\,d_0\to K)\times(\mathrm{Fin}\,d_1\to K)$,
\lean{AlgVec} and \lean{RatVec} the predicates ``all coordinates algebraic'' and ``all coordinates
rational'', \leans{RationalOverQbar W} the predicate ``$W$ is the $K$-span of its algebraic points'',
and \leans{Omega K d0 d1} the zero submodule:
\begin{Verbatim}[fontsize=\scriptsize]
def WaldschmidtTheorem1 (LK : Submodule ℚ K) : Prop :=
  ∀ (d0 d1 : ℕ) (Y : Submodule ℚ (E K d0 d1)) (W V : Submodule K (E K d0 d1)),
    FiniteDimensional ℚ Y →
    (∀ p ∈ Y, AlgVec p.1 ∧ ∀ j, p.2 j ∈ LK) →
    RationalOverQbar W →
    (∀ p ∈ Y, p ∈ V) → W ≤ V → V ≠ ⊤ →
    ∃ (d0' d1' : ℕ) (s : E K d0 d1 →ₗ[K] E K d0' d1'),
      Function.Surjective s ∧
      (∀ u : Fin d0 → K, AlgVec u → ∃ u', AlgVec u' ∧ s (u, 0) = (u', 0)) ∧
      (∀ v : Fin d1 → K, RatVec v → ∃ v', RatVec v' ∧ s (0, v) = (0, v')) ∧
      W.map s ≠ ⊤ ∧
      ((d1' : ℚ) - finrank ℚ ↥(Y.map (s.restrictScalars ℚ) ⊓ Omega K d0' d1')
          +
          finrank ℚ ↥(Y.map (s.restrictScalars ℚ))) /
        ((d0' + d1' : ℚ) - finrank K ↥(W.map s)) ≤
      ((d1 : ℚ) - finrank ℚ ↥(Y ⊓ Omega K d0 d1)) /
        ((d0 + d1 : ℚ) - finrank K ↥V)

theorem waldschmidtTheorem1_p : WaldschmidtTheorem1 ℂ_[p] (L p)
\end{Verbatim}
Corollary~\ref{cor:six} is \leans{RoyCor2 p}, the product form of Roy's Corollary~2 with
``$\Qbar$-linearly independent'' expressed as: no nontrivial relation with algebraic coefficients;
Corollary~\ref{cor:baker} is \leans{BakerBrumer p}, the conjunction of the two statements as written
(\lean{LogIrr/Lp.lean}). Theorem~\ref{thm:general} is stated for \leans{ContAut p}, the structure
of ring automorphisms of $\Cp$ that are isometries (\lean{LogIrr/Galois.lean}).

\section{Mathematical route}\label{sec:route}

\subsection{The logarithm and the Galois action}\label{sec:galois}

On $\cU$ the series $\log$ converges and is a homomorphism $(\cU,\cdot)\to(\Cp,+)$
(\lean{LogIrr.logHom}; proved by a binomial double series, without formal power series). Its
kernel consists of $p$-power roots of unity (\lean{logKer}). On the disc
$D=\{|x-1|<\rho_p\}$, $\rho_p=p^{-1/(p-1)}$, one has $\exp\circ\log=\mathrm{id}$, and
$\log\circ\exp=\mathrm{id}$ on $\{|y|<\rho_p\}$ (\lean{exp_logU}, \lean{logU_exp}). The last two
are proved without composing power series: the defect $g(v)=\exp(\log v)/v$ satisfies
$|g(v)-1|\le|v-1|^2/\rho_p$ by quadratic bounds on both series and is a homomorphism on $D$, while
$|w^{p^k}-1|=|w-1|\,p^{-k}$ exactly on $D$; applying the bound to $v^{p^k}$ gives
$|g(v)-1|\le|v-1|^2p^{-k}/\rho_p$ for every $k$, so $g(v)=1$.

Every $\sigma\in\Gal(\Qpbar/\Qp)$ is an isometry, by the uniqueness of the extended absolute
value, and extends uniquely to a continuous ring automorphism of $\Cp$ fixing $\Qp$. Any
continuous ring homomorphism commutes with the series $\log$ on $\cU$, and an isometric
automorphism preserves $\Qbar$, $\cU$, $L$ and $\cL$ (\lean{LogIrr/Galois.lean},
\lean{Galois2.lean}). There is no branch issue: $\logp$ is single-valued, so
$\sigma(\logp\alpha)=\logp(\sigma\alpha)$ is an identity, not a congruence modulo $2\pi i\ZZ$.

\subsection{The conjugation argument}\label{sec:conj}

\begin{proposition}[\lean{LogIrr.thmA}]\label{prop:A}
Let $\sigma$ be a continuous automorphism of $\Cp$, $t\in\cL\setminus\Qbar$ and $u\in\cL$. Suppose
$\sigma t\in\Qbar+\Qbar t$ and that $1,u,\sigma u$ are linearly independent over $\Qbar$. Then
$tu\notin\cL$.
\end{proposition}

\begin{proof}
Write $\sigma t=a+bt$ with $a,b\in\Qbar$; then $b\neq0$, since $t\notin\Qbar$ and $\sigma$
preserves $\Qbar$. Suppose $v=tu\in\cL$. Then $\sigma v=a\,\sigma u+bt\,\sigma u$, so
$t\,\sigma u=b^{-1}(\sigma v-a\,\sigma u)\in\cL$, because $\sigma(\cL)=\cL$. The matrix
\[
  \begin{pmatrix}1&u&\sigma u\\ t&tu&t\,\sigma u\end{pmatrix}
\]
has entries in $\cL$, rank $\le1$, rows that are $\Qbar$-independent (as $t\notin\Qbar$) and
columns that are $\Qbar$-independent (by hypothesis). Corollary~\ref{cor:six} says its rank is
$2$.
\end{proof}

Theorem~\ref{thm:general} follows from Proposition~\ref{prop:A} and Corollary~\ref{cor:baker}:
a nonzero $t\in L$ is transcendental, and if $u,\sigma u\in L$ are $\QQ$-independent then
$1,u,\sigma u$ are $\Qbar$-independent. For the first form of Theorem~\ref{thm:general}, if
$\sigma u=ru$ with $r\in\QQ$ then $\sigma^nu=r^nu$, so $r^n=1$ and $r=\pm1$
(\lean{linearIndependent_pair_of_orbit}).

\subsection{The quadratic instances}\label{sec:instances}

Let $d>0$ be a non-residue modulo $p$. Then $d$ is not a square in $\Qp$, $X^2-d$ is irreducible
over $\Qp$, and some $\sigma\in\Gal(\Qpbar/\Qp)$ swaps the two roots $\pm\sqrt d$; it fixes $\Qp$,
hence $t=\logp a$ for $a\in\ZZ$, and sends $\logp x$ to $\logp\bar x$ for $x\in\ZZ[\sqrt d]$
(\lean{LogIrr/Quad.lean}). For $N=p^2-1$ the Frobenius congruence $x^p\equiv\bar x\pmod p$ in
$\ZZ[\sqrt d]$ (Euler's criterion for the non-residue $d$) gives $x^N\equiv1\pmod p$ whenever
$p\nmid N(x)$, so $\logp x=N^{-1}\log(x^N)$ is defined by the series and lies in $L$. That $t\neq0$
follows from the kernel description: $a^{NM}=1$ is impossible for $|a|\ge2$.

The one arithmetic input of Theorem~\ref{thm:quad} is that $\logp x$ and $\logp\bar x$ are
$\QQ$-linearly independent when $a',b'>0$, $p\nmid N(x)$ and $|N(x)|\ge2$
(\lean{Quad.linearIndependent_pair}). A relation gives $(x^b\bar x^c)^M=1$ in $\Cp$ for integers
$b,c$ not both zero and some $M\ge1$; applying $\sigma$ and multiplying, $N(x)^{(b+c)M}=1$ in
$\QQ$, so $c=-b$; then $x^{bM}=\bar x^{bM}$ in $\ZZ[\sqrt d]$, which is impossible for $b\neq0$
because the $\sqrt d$-coordinate of $x^k$ is positive for all $k\ge1$. For Theorem~\ref{thm:e2}
the original development (\lean{LogIrr/Indep.lean}) argues instead with the $2$-adic and $7$-adic
valuations of a relation $2^{aM}(3+\sqrt2)^{bM}(3-\sqrt2)^{cM}=1$ in $\ZZ[\sqrt2]$, which is a
Euclidean domain in which $\sqrt2$, $3\pm\sqrt2$ are non-associate primes; the repository keeps
both proofs, and \lean{Inst/Sqrt2.lean} re-derives Theorem~\ref{thm:e2} from
Theorem~\ref{thm:quad}.

Why these numbers: the hypotheses of Theorem~\ref{thm:general} need a logarithm whose
$\Qbar$-line is $\sigma$-stable and a logarithm whose line is moved to an independent one. A
rational $a$ gives $t\in\Qp$, fixed by all of $\Gal(\Qpbar/\Qp)$. Units such as $1+\sqrt2$ fail,
since $\sigma\varepsilon=-\varepsilon^{-1}$ keeps the line stable; so do $\logp2\cdot\logp3$ and all
squares $(\logp\alpha)^2$, whose lines are stable. The congruence $p\equiv\pm3\pmod 8$ is exactly
the condition $\sqrt2\notin\Qp$.

\subsection{From Theorem~\ref{thm:waldschmidt} to the corollaries}\label{sec:roy}

Roy's derivation of his Corollary~2 from Theorem~1 \cite[\S\S1--4]{Roy1992} is linear algebra
over $K$, $\Qbar$ and $\QQ$ together with the combinatorics of his admissible categories; the only
field-dependent datum is $\omega$. The formalization of that derivation over $\CC$
\cite{StrongSixLean} was ported to a field $K$ of characteristic $0$ and a $\QQ$-subspace
\lean{LK} by a script (replacing $\CC$ by $K$, the logarithms by \lean{LK}, and $\Omega$ by $0$)
with a few hand patches; with $\Omega=0$ every occurrence of the period terms collapses, which is
Roy's remark on p.~24. The result (\lean{LogIrr/Roy/}, about $2{,}700$ lines) is
\begin{Verbatim}
theorem strongSix_of_theorem1 :
    WaldschmidtTheorem1 K LK → StrongSixExponentials K LK
\end{Verbatim}

Corollary~\ref{cor:baker} is derived from Theorem~\ref{thm:waldschmidt} directly
(\lean{LogIrr/Roy/Baker.lean}), along the lines of \cite[Cor.~3.3]{Waldschmidt1988} to which Roy
points in his Remark~(iii), p.~37: transcendence of a nonzero $\ell\in L$ from the Gel'fond data
$\Ga\times\Gm$, $Y=\QQ(1,\ell)$, $W=V=K(1,\ell)$, where Roy's inequality forces $s$ to kill $Y$;
the homogeneous relation $\ell_2=\beta_1\ell_1$ from Schneider data $\Ga\times\Gm$, $W=0$; and the
inhomogeneous relation $\ell_2=\beta_0+\beta_1\ell_1$ from $\Ga^2\times\Gm$,
$V=\{w=\beta_0z_0+\ell_1z_1\}$, $W=K\cdot((1,0),\beta_0)$, with a case analysis on the two blocks
of $s$. Only two logarithms are needed for Theorem~\ref{thm:general}. The homogeneous statement
for all $n$ is Brumer's $p$-adic theorem \cite{Brumer1967}; we did not formalize it.

\subsection{Theorem~\ref{thm:waldschmidt}: what changes over $\Cp$}\label{sec:thm1}

The proof over $\CC$ \cite{StrongSixLean} is a transcendence proof by Laurent's interpolation
determinants \cite{Laurent1994}. Given $(Y,W,V)$ and parameters $(S,T,D_0,D_1)$ one forms the
matrix of the derivatives $D_{w_1}\cdots D_{w_t}X^\lambda Y^\mu$ along a basis of the algebraic
points of $W$, evaluated at the grid points $\exp_G(\sum s_i\eta_i)$, $\eta_i$ a $\QQ$-basis of
$Y$. Either the columns are dependent, and Philippon's multiplicity estimate \cite{Philippon1986}
produces an obstruction subgroup $H=h_0\times T_U$ whose cokernel is the map $s$; or a maximal
minor $\Delta\neq0$ is bounded above analytically and below by Liouville's inequality, and the
bounds contradict each other for large parameters. The $p$-adic proof keeps this architecture
and the same parameters, and changes four things.

\emph{The multiplicity estimate} needs nothing: \lean{StrongSix.M2.multEst_of_isAlgClosed} of
\cite{StrongSixLean} is Philippon's theorem with derivatives on $\Ga^{d_0}\times\Gm^{d_1}$ over
every algebraically closed field of characteristic $0$ (following Roy's affine treatment in
\cite[Ch.~5, 8]{DALAG}), and $\Qbar\subset\Cp$ is algebraically closed.

\emph{The field-generic half} of the proof (the reduction to the case $1\le\dim V$, $d_0\le\dim V$;
multilinearity of words of derivations; the interpolation matrix and the dichotomy; the exponent
bookkeeping; the obstruction subgroup, the map $s$ and $\dim s(W)$; the count of inequivalent grid
points; the number field containing the data and the denominators and houses of the entries) was
checked over $\CC$ by the Lean kernel and re-checked over a field $\mathbb K$ after a mechanical
port (\lean{LogIrr/Thm1/}, about $1{,}700$ lines). Three hand patches: Roy's preliminary quotient by
$K\cdot(Y\cap\Omega)$ is vacuous since $\Omega=0$; the point data no longer carry $\exp$; and the
step ``equivalent grid points satisfy $s(\gamma-\gamma')\in\Omega'$'', which over $\CC$ uses
$\ker\exp=2\pi i\ZZ$, takes the multiplicative relation as a hypothesis, discharged $p$-adically
by the injectivity of $\exp$ on its disc.

\emph{The $p$-adic half} (\lean{LogIrr/Padic/}, \lean{LogIrr/PadicCore/}) replaces the archimedean
ingredients:
\begin{enumerate}
\item \emph{The exponential and the small basis.} $\exp$ converges only on $|z|<\rho_p$. Every
  $\ell\in L$ satisfies $N\ell=\log y$ with $y\in\Qbar$ arbitrarily close to $1$: clear the
  denominators of a representation $\ell=\sum q_k\log x_k$ (induction over the span), then take a
  $p$-power, using $|x^{p^r}-1|\le|x-1|\max(|x-1|^{p-1},p^{-1})^r$. Hence a $\QQ$-basis
  $\eta_1,\dots,\eta_\ell$ of $Y$ can be rescaled by one integer $N$, which changes neither $Y$ nor
  $\dim_{\QQ}Y$, so that all second coordinates lie in the disc of $\exp$ and $\exp\eta_{i,2j}$ is
  algebraic, and all first coordinates are as small as required. Then $\exp$ is additive on the
  grid, the grid points are algebraic, and the injectivity of $\exp$ on its disc gives the
  multiplicative relation above. This is the rescaling $x''=p^ax'$ of
  \cite[\S\S4--5]{Waldschmidt1981}.
\item \emph{The entries.} The entry $(D_{w_1}\cdots D_{w_t}X^\lambda Y^\mu)(g_\gamma)$ at
  $g_\gamma=(\gamma_0,\exp\gamma_1)$ is the sum of its Taylor coefficients along $z\mapsto z\gamma$,
  computed algebraically as $c_k=(1/k!)(D_\gamma^kP)(e)$; the factor $1/k!$ is absorbed by the
  radius, and the Gauss norm of $D_{w_1}\cdots D_{w_t}X^\lambda Y^\mu$ is at most $A^{t}$ when the
  coordinates of the $w_i$ have norm $\le A$, since the integers produced by differentiation cost
  nothing $p$-adically. No analytic function of several variables is needed.
\item \emph{The Schwarz lemma.} The maximum modulus principle on $|z|=2$ is replaced by the
  ultrametric multilinear expansion of the determinant with tails: the determinant of the
  Taylor-coefficient rows vanishes to order $\ge K=M(N-M^n)-\sum t_\nu$, a purely combinatorial
  count shared with the complex proof, and $|\Delta|\le A^{NT_J}p^{-K}$. This is the principle of
  \cite[Lemme~3.4.p]{Waldschmidt1981} and \cite[\S5]{Dasgupta2023}; there is no $N!$ and no
  maximum over a circle.
\item \emph{Liouville at the $p$-adic place.} For a nonzero algebraic integer $\beta$ of a number
  field $F$ of degree $k$ and an embedding $\varphi\colon F\to\Cp$,
  $1\le|\varphi\beta|\cdot\house{\beta}^{\,k}$, where $\house{\beta}$ is the house: the norm
  $N_{F/\QQ}(\beta)$ is the product of the $k$ embeddings $F\to\Cp$, which exist because $\Cp$ is
  algebraically closed, each factor is integral and so has $|\cdot|\le1$, and $N_{F/\QQ}(\beta)$
  is a nonzero integer bounded by $\house\beta^{\,k}$ at the complex places. The exponent is $k$
  rather than $k-1$ as over $\CC$, which only changes constants.
\end{enumerate}
The assembly is the complex one with the radius $r_0=1/p$, the two new bounds, and the
logarithmic inequality $(M/2-T_J)\log p\le T_J\log A+k\log N+k\log E+k\log H$ in place of its
complex counterpart; the final growth comparison is reused verbatim. The $p$-adic analytic side is
smaller than the complex one: no $N!$, no exponential of the size of the grid, no Siegel lemma, no
auxiliary function on a polydisc.

\emph{Comparison with the published $p$-adic results.} Waldschmidt \cite{Waldschmidt1981} proves,
for any complete non-archimedean field of characteristic $0$ and residue characteristic $p$, the
splitting theorem (Th\'eor\`eme~1.1.p) and the rank bound (Th\'eor\`eme~2.1.p) by Schneider's
method, with a $p$-adic Siegel lemma, the ultrametric interpolation lemma and Masser's zero
estimate without multiplicities; there is no derivative, no $\Ga$ factor and no subspace $W$.
Theorem~\ref{thm:waldschmidt} adds the $\Ga^{d_0}$ factor (algebraic constants in the entries),
derivatives along a $\Qbar$-rational $W\neq0$, the general $V$ and the cokernel $s$, and uses
interpolation determinants instead of Siegel's lemma. Th\'eor\`eme~2.1.p is the case $d_0=0$,
$W=0$, through Roy's \S4. The analytic subgroup theorem of \cite{FuchsPham2015b} is the Gel'fond
case $W=V$ with one point. Dasgupta \cite[\S5]{Dasgupta2023} proves the $p$-adic
Waldschmidt--Masser theorem (entries in $L$, no constants, no derivatives). Laurent's paper
\cite{Laurent1989}, which Roy says uses the $p$-adic theorem, was not accessible to us.

\section{Related work}\label{sec:related}

\emph{The $p$-adic linear-subgroup theorem.} Serre proved the $p$-adic six exponentials theorem
\cite{Serre1967} and Brumer the $p$-adic Baker theorem \cite{Brumer1967}. Waldschmidt's
\cite{Waldschmidt1981} has a second part, ``le cas $p$-adique'', proving the several-variable
generalization of the six exponentials theorem and the bound $r_p\ge r/2$ for the $p$-adic rank
of units; the Budapest and Grenoble talks \cite{Waldschmidt1984} present the same result. The
mixed statement with a derivative subspace is Theorem~4.1 of \cite{Waldschmidt1988}, stated and
proved over $\CC$. Roy \cite{Roy1992} states it for $K=\CC$ or $\Cp$ with $\omega=0$, builds his
rank theory on it for both fields, and applies it $p$-adically in his \S6; see also
\cite{Roy1993}. Later $p$-adic uses cite Roy: \cite{Jaulent2002}, \cite[\S3]{CalegariMazur2009},
\cite[Thm~1.8]{BetinaDimitrov2021}, \cite[Thm~2.2.1]{Maksoud2023}. Waldschmidt's survey
\cite[\S\S5--6]{Waldschmidt2023} says that for the strong six exponentials theorem ``as always,
the situation is the same in the $p$-adic case''. On the Gel'fond side, the $p$-adic analytic
subgroup theorem is due to Matev \cite{Matev2010} and Fuchs--Pham
\cite{FuchsPham2015a,FuchsPham2015b}; Dasgupta \cite{Dasgupta2023} and Dasgupta--Kakde
\cite{DasguptaKakde2026} treat the archimedean and $p$-adic structural rank conjectures. We found
no proof written for $\Cp$ of the mixed statement. The statement should be regarded as folklore
since Roy, and our claim is only that we could not locate a written proof.

\emph{Products of logarithms and conjugation.} Diaz \cite{Diaz2004} used complex conjugation with
the six exponentials theorem to show, for instance, that $\log a\cdot\log(2+i)\notin\cL$ for real
$\log a$, and in \cite{Diaz2007} derived from Roy's theorem partial cases of the strong four
exponentials conjecture, including the ``one of two implies both'' upgrade that
Theorem~\ref{thm:general} transposes. Waldschmidt's surveys \cite{Waldschmidt2005a,Waldschmidt2005b}
collect these results; none has $p$-adic content. Momot \cite{Momot2010} generalizes Diaz by Weil
restriction to real subfields and leaves the ultrametric analogue to a further paper.
Betina--Dimitrov \cite{BetinaDimitrov2021} and Maksoud \cite{Maksoud2023} use the strong six
exponentials theorem over $\Qpbar$ for ``one of two'' non-vanishing statements and leave ``both''
to the strong four exponentials conjecture; the quantities there are $2\times2$ minors, not
products.

\emph{Formalizations.} Machine-checked transcendence results before this work: $e$ and $\pi$ in
several provers, Lindemann--Weierstrass \cite{Bernard2017,Eberl2021}, Liouville numbers (Mathlib),
Gelfond--Schneider in Lean \cite{KaratarakisWiedijk2026}, and the author's strong six exponentials
theorem over $\CC$ with Waldschmidt's theorem and Philippon's multiplicity estimate
\cite{StrongSixLean}, on which the present library is built. The library
\cite{DiazModulus} (unrefereed; its README reports standard axioms) claims the classical six exponentials
theorem, qualitative Baker's theorem and Gelfond--Schneider over $\CC$, and carries Roy's strong six
exponentials theorem as a hypothesis; its README mentions a branch, not inspected by us, for
Brumer's $p$-adic theorem. Mathlib has $\Cp$ and the generic exponential but no $p$-adic logarithm
and no radius bound for $\exp$ over $\Cp$; these were built here. The novelty claims of
Section~\ref{sec:main} rest on web, arXiv and zbMATH searches recorded with the paper; MathSciNet
was not available to us.

\section{AI-assisted formalization}\label{sec:workflow}

The prose proofs, the Lean code and the text of this paper were produced by AI models (Claude,
Anthropic) working in Claude Code under the direction of the author, in the following order. A
note was written stating Theorem~\ref{thm:e2} and proving it modulo two inputs labelled as taken
from the literature, Corollaries~\ref{cor:six} and~\ref{cor:baker} over $\Cp$, and checking line by
line that Roy's reduction is field-independent. A second note classified every lemma of the
complex Lean proof of Waldschmidt's theorem as field-independent or archimedean and supplied the
four $p$-adic replacements of Section~\ref{sec:thm1}. The Lean files were then written against
these notes: first Theorem~\ref{thm:e2} with Corollaries~\ref{cor:six} and~\ref{cor:baker} as
explicit hypotheses, then the two corollaries from Theorem~\ref{thm:waldschmidt} as a hypothesis,
then Theorem~\ref{thm:waldschmidt} itself, so that each implication was checked before the next
input was attempted. The complex formalization was reused by mechanical renaming where it was
field-generic and reproved where it was not. The whole development took two days.

An independent AI session, separate from the ones that wrote the proofs, audited the definitions
of Section~\ref{sec:defs} against Roy's paper and wrote the trust document in the repository; another
ran the literature search of Section~\ref{sec:related}. Apart from the check by the Lean kernel,
all verification so far has been carried out by AI systems. No human expert has yet reviewed the
Lean definitions against the literature or read the proofs; we would be grateful for corrections.
The author is responsible for the intended statements and for the claims made here.

\section{Formal artifact and verification}\label{sec:verify}

The formalization uses Lean~4 \cite{Lean4} and Mathlib \cite{Mathlib}.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Repository & \url{https://github.com/telaviv/p-adic-log-products} \\
Commit & \lean{9e4570067a2140f7193e3befee3bf0f1335419d8} \\
Lean & \lean{leanprover/lean4:v4.35.0} \\
Mathlib & \lean{v4.35.0} \\
Mathlib commit & \lean{56a005855ea17e0b0958f73ec801ae140b0a1679} \\
Dependency & \url{https://github.com/telaviv/strong-six-exponentials} \\
Dependency commit & \lean{1625bdf3c0a7d9222bacd876d738d7540109bea6} \\
\bottomrule
\end{tabular}
\end{center}

The toolchain and package revisions are pinned in \lean{lean-toolchain} and
\lean{lake-manifest.json}. The library \lean{LogIrr} has 50 files and about $10{,}400$ lines; from
the dependency it imports only field-generic modules (the multiplicity estimate, the invariant
derivations, heights and houses, Liouville's inequality), none of which mentions $\CC$.

\begin{center}
\begin{tabular}{@{}lrp{0.55\textwidth}@{}}
\toprule
Directory & Lines & Content \\
\midrule
\lean{LogIrr/} (top level) & 3{,}022 & the logarithm on $\cU$, $\exp\circ\log$, the Galois action, the arithmetic of $3\pm\sqrt2$, Proposition~\ref{prop:A}, Theorems~\ref{thm:e2}, \ref{thm:quad}, \ref{thm:general} \\
\lean{LogIrr/Roy/} & 3{,}376 & Theorem~\ref{thm:waldschmidt} $\Rightarrow$ Corollaries~\ref{cor:six}, \ref{cor:baker}, over any field of characteristic $0$ \\
\lean{LogIrr/Thm1/} & 1{,}680 & the field-generic half of the proof of Theorem~\ref{thm:waldschmidt} \\
\lean{LogIrr/Padic/} & 982 & the $p$-adic half and the assembly \\
\lean{LogIrr/PadicCore/} & 942 & the $p$-adic exponential and the ultrametric determinant bound \\
\lean{LogIrr/Inst/} & 270 & the instances of Theorem~\ref{thm:quad} \\
\bottomrule
\end{tabular}
\end{center}

To build the library at the pinned revision:
\begin{Verbatim}
git clone https://github.com/telaviv/p-adic-log-products
cd p-adic-log-products
git checkout 9e4570067a2140f7193e3befee3bf0f1335419d8
lake exe cache get
lake build
\end{Verbatim}
The build compiles the dependency's multiplicity estimate and takes about fifteen minutes on a
desktop once Mathlib is cached. To inspect the endpoints and their axiom closures, run
\texttt{lake env lean Axioms.lean}; the file contains, among queries for the intermediate results,
\begin{Verbatim}
#print axioms LogIrr.e2_unconditional
#print axioms LogIrr.Quad.main_unconditional
#print axioms LogIrr.thm51_pm_unconditional
#print axioms LogIrr.Padic.waldschmidtTheorem1_p
#print axioms LogIrr.royCor2
#print axioms LogIrr.bakerBrumer
\end{Verbatim}
Every one of the 44 queries yields \texttt{[propext, Classical.choice, Quot.sound]}; the output is
recorded in the repository's \lean{TRUST.md}. The source contains no \lean{sorry}, no \lean{axiom}
declaration and no \lean{native_decide}. These checks concern the named declarations and their
dependencies; the mathematical meaning of the results also depends on the definitions reproduced
in Section~\ref{sec:defs}, and \lean{TRUST.md} compares each of them with its source.

\section{Open questions}\label{sec:open}

\begin{enumerate}
\item A proof written for $\Cp$ of the mixed Theorem~\ref{thm:waldschmidt} in the literature,
  perhaps in \cite{Laurent1989}, would make Section~\ref{sec:thm1} a confirmation rather than a
  first proof.
\item The complex analogue of Theorem~\ref{thm:e2}, and the strong four exponentials conjecture
  over $\Cp$: the method says nothing about $\logp2\cdot\logp3$ or about $(\logp\alpha)^2$, whose
  $\Qbar$-lines are stable under $\Gal(\Qpbar/\Qp)$.
\item A ``swap'' version of Theorem~\ref{thm:general}, with $\sigma t\in\Qbar+\Qbar u$ and
  $1,t,\sigma u$ independent, gives instances in cyclic cubic fields such as
  $\logp\theta\cdot\logp\tau\theta$ for $\theta=2\cos(2\pi/7)$; it has no complex counterpart,
  since it needs a Galois element of order $3$ acting continuously. It is proved in the project
  notes but not formalized.
\item Brumer's theorem for all $n$, and the ``one of two'' statements of
  \cite{BetinaDimitrov2021,Maksoud2023} that the local Galois action upgrades to ``both''.
\end{enumerate}

\section*{Acknowledgements}

We thank Michel Waldschmidt for making his papers and \cite{DALAG} freely available.

\bibliographystyle{amsplain}
\bibliography{references}

@article{Roy1992,
  author  = {Roy, Damien},
  title   = {Matrices whose coefficients are linear forms in logarithms},
  journal = {J. Number Theory},
  volume  = {41},
  year    = {1992},
  pages   = {22--47}
}

@incollection{Roy1993,
  author    = {Roy, Damien},
  title     = {On the $v$-adic independence of algebraic numbers},
  booktitle = {Advances in Number Theory ({K}ingston, 1991)},
  publisher = {Oxford Univ. Press},
  address   = {New York},
  year      = {1993},
  pages     = {441--451}
}

@incollection{Waldschmidt1988,
  author    = {Waldschmidt, Michel},
  title     = {On the transcendence methods of {G}el'fond and {S}chneider in several variables},
  booktitle = {New Advances in Transcendence Theory ({D}urham, 1986)},
  editor    = {Baker, Alan},
  publisher = {Cambridge Univ. Press},
  address   = {Cambridge},
  year      = {1988},
  pages     = {375--398}
}

@article{Waldschmidt1981,
  author  = {Waldschmidt, Michel},
  title   = {Transcendance et exponentielles en plusieurs variables},
  journal = {Invent. Math.},
  volume  = {63},
  year    = {1981},
  pages   = {97--127}
}

@incollection{Waldschmidt1984,
  author    = {Waldschmidt, Michel},
  title     = {A lower bound for the $p$-adic rank of the units of an algebraic number field},
  booktitle = {Topics in Classical Number Theory ({B}udapest, 1981)},
  series    = {Colloq. Math. Soc. J\'anos Bolyai},
  volume    = {34},
  publisher = {North-Holland},
  address   = {Amsterdam},
  year      = {1984},
  pages     = {1617--1650}
}

@book{DALAG,
  author    = {Waldschmidt, Michel},
  title     = {Diophantine Approximation on Linear Algebraic Groups},
  series    = {Grundlehren der Mathematischen Wissenschaften},
  volume    = {326},
  publisher = {Springer-Verlag},
  address   = {Berlin},
  year      = {2000},
  note      = {Chapters 5 and 8 by Damien Roy}
}

@incollection{Waldschmidt2005a,
  author    = {Waldschmidt, Michel},
  title     = {Variations on the six exponentials theorem},
  booktitle = {Algebra and Number Theory ({H}yderabad, 2003)},
  publisher = {Hindustan Book Agency},
  address   = {Delhi},
  year      = {2005},
  pages     = {338--355}
}

@article{Waldschmidt2005b,
  author  = {Waldschmidt, Michel},
  title   = {Further variations on the six exponentials theorem},
  journal = {Hardy-Ramanujan J.},
  volume  = {28},
  year    = {2005},
  pages   = {1--9}
}

@incollection{Waldschmidt2023,
  author    = {Waldschmidt, Michel},
  title     = {The four exponentials problem and {S}chanuel's conjecture},
  booktitle = {Mathematics Going Forward},
  series    = {Lecture Notes in Math.},
  volume    = {2313},
  publisher = {Springer, Cham},
  year      = {2023},
  pages     = {579--592}
}

@article{Philippon1986,
  author  = {Philippon, Patrice},
  title   = {Lemmes de z\'eros dans les groupes alg\'ebriques commutatifs},
  journal = {Bull. Soc. Math. France},
  volume  = {114},
  year    = {1986},
  pages   = {355--383},
  note    = {Errata et addenda: ibid. 115 (1987), 397--398}
}

@article{Laurent1989,
  author  = {Laurent, Michel},
  title   = {Rang $p$-adique d'unit\'es et action de groupes},
  journal = {J. Reine Angew. Math.},
  volume  = {399},
  year    = {1989},
  pages   = {81--108}
}

@article{Laurent1994,
  author  = {Laurent, Michel},
  title   = {Linear forms in two logarithms and interpolation determinants},
  journal = {Acta Arith.},
  volume  = {66},
  year    = {1994},
  number  = {2},
  pages   = {181--199}
}

@article{Serre1967,
  author  = {Serre, Jean-Pierre},
  title   = {D\'ependance d'exponentielles $p$-adiques},
  journal = {S\'eminaire Delange-Pisot-Poitou. Th\'eorie des nombres},
  volume  = {7},
  number  = {2},
  year    = {1965/66},
  note    = {Exp. No. 15, 14 pp.}
}

@article{Brumer1967,
  author  = {Brumer, Armand},
  title   = {On the units of algebraic number fields},
  journal = {Mathematika},
  volume  = {14},
  year    = {1967},
  pages   = {121--124}
}

@misc{Matev2010,
  author       = {Matev, Tzanko},
  title        = {The $p$-adic analytic subgroup theorem and applications},
  howpublished = {arXiv:1010.3156},
  year         = {2010}
}

@article{FuchsPham2015a,
  author  = {Fuchs, Clemens and Pham, Duc Hiep},
  title   = {Commutative algebraic groups and $p$-adic linear forms},
  journal = {Acta Arith.},
  volume  = {169},
  year    = {2015},
  pages   = {115--147}
}

@article{FuchsPham2015b,
  author  = {Fuchs, Clemens and Pham, Duc Hiep},
  title   = {The $p$-adic analytic subgroup theorem revisited},
  journal = {$p$-Adic Numbers Ultrametric Anal. Appl.},
  volume  = {7},
  year    = {2015},
  pages   = {143--156}
}

@article{Dasgupta2023,
  author  = {Dasgupta, Samit},
  title   = {Ranks of matrices of logarithms of algebraic numbers {I}: the theorems of {B}aker and {W}aldschmidt--{M}asser},
  journal = {Essent. Number Theory},
  volume  = {2},
  year    = {2023},
  pages   = {93--138}
}

@article{DasguptaKakde2026,
  author  = {Dasgupta, Samit and Kakde, Mahesh},
  title   = {Ranks of matrices of logarithms of algebraic numbers {II}: the matrix coefficient conjecture},
  journal = {Adv. Math.},
  volume  = {487},
  year    = {2026},
  pages   = {110753}
}

@article{Diaz2004,
  author  = {Diaz, Guy},
  title   = {Utilisation de la conjugaison complexe dans l'\'etude de la transcendance de valeurs de la fonction exponentielle usuelle},
  journal = {J. Th\'eor. Nombres Bordeaux},
  volume  = {16},
  year    = {2004},
  pages   = {535--553}
}

@article{Diaz2007,
  author  = {Diaz, Guy},
  title   = {Produits et quotients de combinaisons lin\'eaires de logarithmes de nombres alg\'ebriques: conjectures et r\'esultats partiels},
  journal = {J. Th\'eor. Nombres Bordeaux},
  volume  = {19},
  year    = {2007},
  pages   = {373--391}
}

@misc{Momot2010,
  author       = {Momot, Aleksander},
  title        = {Density of rational points on commutative group varieties and small transcendence degree},
  howpublished = {arXiv:1011.3368},
  year         = {2010}
}

@article{Jaulent2002,
  author  = {Jaulent, Jean-Fran\c{c}ois},
  title   = {Classes logarithmiques des corps totalement r\'eels},
  journal = {Acta Arith.},
  volume  = {103},
  year    = {2002},
  pages   = {1--7}
}

@article{CalegariMazur2009,
  author  = {Calegari, Frank and Mazur, Barry},
  title   = {Nearly ordinary {G}alois deformations over arbitrary number fields},
  journal = {J. Inst. Math. Jussieu},
  volume  = {8},
  year    = {2009},
  pages   = {99--177}
}

@article{BetinaDimitrov2021,
  author  = {Betina, Adel and Dimitrov, Mladen},
  title   = {Geometry of the eigencurve at {CM} points and trivial zeros of {K}atz $p$-adic {$L$}-functions},
  journal = {Adv. Math.},
  volume  = {384},
  year    = {2021},
  pages   = {107724}
}

@article{Maksoud2023,
  author  = {Maksoud, Alexandre},
  title   = {On the rank of {L}eopoldt's and {G}ross's regulator maps},
  journal = {Doc. Math.},
  volume  = {28},
  year    = {2023},
  pages   = {1441--1471}
}

@book{Robert2000,
  author    = {Robert, Alain M.},
  title     = {A Course in $p$-adic Analysis},
  series    = {Graduate Texts in Mathematics},
  volume    = {198},
  publisher = {Springer-Verlag},
  address   = {New York},
  year      = {2000}
}

@misc{KaratarakisWiedijk2026,
  author       = {Karatarakis, Michail and Wiedijk, Freek},
  title        = {A formalization of the {G}elfond--{S}chneider theorem},
  howpublished = {arXiv:2603.24823},
  year         = {2026}
}

@inproceedings{Lean4,
  author    = {de Moura, Leonardo and Ullrich, Sebastian},
  title     = {The {L}ean 4 Theorem Prover and Programming Language},
  booktitle = {Automated Deduction -- CADE 28},
  series    = {Lecture Notes in Computer Science},
  volume    = {12699},
  publisher = {Springer, Cham},
  year      = {2021},
  pages     = {625--635}
}

@inproceedings{Mathlib,
  author    = {{The mathlib Community}},
  title     = {The {L}ean Mathematical Library},
  booktitle = {Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020)},
  publisher = {Association for Computing Machinery},
  address   = {New York},
  year      = {2020},
  pages     = {367--381}
}

@misc{DiazModulus,
  author       = {Perassi, Carlo},
  title        = {diaz-modulus-lean: Transcendence theory in {L}ean 4},
  howpublished = {\url{https://github.com/carlok/diaz-modulus-lean}},
  year         = {2026},
  note         = {Accessed October 2026}
}

@misc{Eberl2021,
  author       = {Eberl, Manuel},
  title        = {The {H}ermite--{L}indemann--{W}eierstra{\ss} transcendence theorem},
  howpublished = {Archive of Formal Proofs, \url{https://isa-afp.org/entries/Hermite_Lindemann.html}},
  year         = {2021}
}

@inproceedings{Bernard2017,
  author    = {Bernard, Sophie},
  title     = {Formalization of the {L}indemann--{W}eierstrass theorem},
  booktitle = {Interactive Theorem Proving ({ITP} 2017)},
  series    = {Lecture Notes in Computer Science},
  volume    = {10499},
  publisher = {Springer, Cham},
  year      = {2017},
  pages     = {65--80}
}

@misc{StrongSixLean,
  author       = {Krisman, Shawn},
  title        = {A {L}ean formalization of {R}oy's strong six exponentials theorem},
  howpublished = {Preprint and Lean library, \url{https://github.com/telaviv/strong-six-exponentials}},
  year         = {2026}
}

@misc{PadicLogProducts,
  author       = {Krisman, Shawn},
  title        = {p-adic-log-products: {L}ean 4 proofs of a $p$-adic linear-subgroup theorem and of products of $p$-adic logarithms outside the linear forms in logarithms},
  howpublished = {\url{https://github.com/telaviv/p-adic-log-products}},
  year         = {2026}
}

\end{document}